\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\allowdisplaybreaks[1]
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\prf}[1]{See \hyperref[#1]{Section~\ref*{#1}} for the proof.}
\tikzset{basic/.style={rounded corners,draw,text width=37mm,align=center,inner sep=4pt,font=\small},
result/.style={basic,thick,fill=gray!10},ext/.style={basic,dashed,draw=citeblue},assume/.style={basic,densely dotted,very thick},arr/.style={-{Stealth[length=2.2mm]},semithick}}

\title[Reciprocal weights and paired cubic periods]{Reciprocal weights for cubic and sextic periods and a comparison with the Fermat curve of degree nineteen}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\keywords{Hypergeometric sum, supercongruence, complex multiplication, reciprocal weight}
\subjclass[2020]{Primary 11B65. Secondary 11A07, 11F11}
\hypersetup{pdftitle={Reciprocal weights for cubic and sextic periods and a comparison with the Fermat curve of degree nineteen},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We eliminate the second moment from two products of truncated hypergeometric sums. At inert primes one product retains three digits even when its unweighted factor vanishes to order two. We compare the cubic periods at $-27$ and $3375$ by a second derivative on a modular curve and evaluate three reciprocal weights. We give corresponding tables at $648,-3969,-3375$ and uniform formulas at four class-number-one sextic parameters. A Gauss sum calculation yields the split floor-binomial table at discriminant $-19$. For the inert table we compare the elliptic curve with a determinant of nine character lines of the Fermat curve of degree nineteen. The tensor square makes the comparison rational and gives the required derivative value by Cartier's operator.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Several of Z.-H.~Sun's congruences in \cite[Conjectures 2.6, 2.23--2.24, 2.31, 2.35--2.36]{SC} and \cite[Conjectures 5.6, 5.23--5.24, 5.31, 5.34--5.37]{SA} involve reciprocal weights at the same arguments as Ramanujan series. Some ask for an individual sum and others for a product. This distinction matters at inert primes. The product can often be evaluated without dividing by the unweighted sum. For the individual values at discriminant $-15$ we need a comparison of derivatives one digit beyond the unweighted result.

Sun and Ye \cite[Theorems 1.7--1.8, 1.16 and 1.19--1.22]{SY} evaluate earlier split periods. Sun \cite[Theorems 5.2--5.5, 5.9, 6.2 and 6.5]{S26} gives earlier split linear weights and reciprocal sums through $p-2$. His Theorem 2.2 and Remarks 5.1 and 6.1 also cover reductions to higher moments. We distinguish the final summands and the inert formulas throughout. Earlier arguments for our second table include the polynomial moments in \cite[\S9]{DT} and the weighted congruence of \cite[Theorem G]{FB}. We use the modular method of Beukers \cite{Be} and the level-six computations of Pineda Montoya and Men\dj u\v{s}i\'c \cite[\S14]{MS}. In particular our cubic argument applies the proof of their Theorem 14.7 to its two hypergeometric source periods. For the sextic parameters we check the specific comparison needed at regular primes and use exact arithmetic at the remaining fibres, drawing on the construction in \cite[\S28]{MS}. We make no claim of priority for these inputs or for any sum already evaluated there.

\subsection{Notation}
Let $p>3$ be prime, $b$ an integer prime to $p$ and $d\in\{3,4,6\}$, requiring $p>5$ for $d=6$. Let $z=N/b$ and $c=(d-1)/d^2$, where
\[
\begin{array}{c|ccc}
 d&3&4&6\\\hline
 N&108&256&1728\\
 g_k&\binom{2k}k^2\binom{3k}k &(4k)!/(k!)^4 &(6k)!/((3k)!(k!)^3)
\end{array}
\]
For a sign $\psi$ define signed sums
\[
 (S,K,T,C,D,V)=\psi\sum_{k=0}^{p-1}\frac{g_k}{b^k}
 \left(1,k,k^2,\frac1{k+1},\frac1{(k+1)^2},\frac1{2k-1}\right).
\]
We use $\psi=1$ unless specified. Cancel rational factors before reducing. The factorial valuations at $k=p-1$ and $(p+1)/2$ are respectively three and at least one. Thus all terms are integral at $p$. Symbols $(a/p)$ denote Legendre symbols. Throughout, a split table uses modulus $p^3$ except for $D$, which uses $p^2$. An inert table uses $p^2$ unless a different precision is specified.

\subsection{Main results}
\begin{introtheorem}[Elimination]\label{A}
For all the preceding parameters, modulo $p^3$,
\begin{align*}
 S(C+\psi p^2)&\equiv S^2-\frac{1-z}{cz}K^2+p^2,\\
 SV&\equiv-2(1-z)(K^2+SK)+(2cz-1)S^2+2czp^2.
\end{align*}
In particular if $S\equiv0\bmod p^2$ and $K\equiv\pm ap\bmod p^2$, with $a$ integral at $p$, then $SV\equiv(2cz-2(1-z)a^2)p^2\bmod p^3$.
\end{introtheorem}
\prf{elim} The first congruence is Sun's product \cite[Corollaries 2.2--2.4]{S26} with $m=4/z$, because $C+\psi p^2$ is the sum through $p-2$ modulo $p^3$. The second also follows by multiplying \cite[Theorem 5.1]{S22} by the unweighted sum and inserting the first congruence. We give a common proof to keep the endpoint corrections explicit.
\begin{introtheorem}[Cubic pair]\label{B}
Let $p>5$, $e=(p/3)$ and $d=3$. Use subscripts $1,2$ for $b=-27,3375$, respectively. If $(-15/p)=1$, put $p=mx^2+(15/m)y^2$, $m=1$ or $3$, and $Y=y^2/m$. Then
\begin{align*}
 C_1&\equiv e(-84Y+2p)-p^2,& C_2&\equiv e(60Y+2p)-p^2,\\
 D_1&\equiv-96eY-(1-e)p,&D_2&\equiv e(-1320Y+37p)-p,\\
 V_1&\equiv e\left(148Y/3-26p/9+p^2/(36Y)\right),\\
 V_2&\equiv e\left(3508Y/75-1954p/1125-287p^2/(22500Y)\right).
\end{align*}
If $(-15/p)=-1$, put $n=\lfloor p/3\rfloor$, $j=\lfloor p/15\rfloor$ and
$(c_7,c_{11},c_{13},c_{29})=(16,4,256,64)$. Then
\[
 C_1\equiv \frac{c_{p\bmod30}}{40\cdot5^n}\binom nj^2\pmod p .
\]
Modulo $p^2$ the remaining values are
\begin{align*}
 D_1&\equiv13C_1/2+(3e-1)p,& V_1&\equiv-16C_1/9-8ep/3,\\
 C_2&\equiv-20C_1-12ep,& D_2&\equiv-130C_1-(1+111e)p,\\
 V_2&\equiv-64C_1/225-152ep/375 .
\end{align*}
\end{introtheorem}
\prf{cubic} Here the alternatives are the two reduced classes for discriminant $-60$ \cite[Ch.~1]{Cox}. In particular $e=1,-1$ respectively. This is the pair of versions \cite[2.31]{SC} and \cite[5.31]{SA}.

\begin{introtheorem}[Three further bases]\label{C}
Take $d=4$ at $648,-3969$ and $d=6$ at $-3375$. Use $p>3$ at $648$, $p>3$ with $p\ne7$ at $-3969$ and $p>7$ at $-3375$. Put $\psi=f=(-15/p)$ only at $-3375$.
At $648$ use $X=x^2$ for the split case $p=x^2+4y^2$. For $p\equiv3\bmod4$ put $A=(2p+2-2^{p-1})\binom{(p-1)/2}{\lfloor p/4\rfloor}^2$. Then
\[
\begin{array}{c|cc}
 &\text{split}&\text{inert}\\\hline
 C&10X/3-4p/3-p^2&-3A/2-p/3\\
 D&(112X-64p)/9&-11A-10p/9\\
 V&-76X/27+104p/81+67p^2/(324X)&-2A/9+10p/81
\end{array}
\]
At the two negative bases, if $(p/7)=1$ write $p=x^2+7y^2$, $Y=y^2$, $P=p^2/Y$. Then
\[
\begin{array}{c|cc}
 &-3969&-3375\\\hline
 C&-196Y/3+2p-p^2&-188Y/5+2p-fp^2\\
 D&(-356x^2+188p)/9&172Y/25-(7/5+f)p\\
 V&4204Y/189-7090p/3969-2929P/111132
   &5084Y/225-2138p/1125-11P/500
\end{array}
\]
If $(p/7)=-1$ let $R=\sum_{k=0}^{(p-1)/2}\binom{2k}k^3/(k+1)$. Then
\[
\begin{array}{c|cc}
 &-3969&-3375\\\hline
 C&-21R-64p/3&15R/4+18p/5\\
 D&-154R-1612p/9&69R/2+(963/25-f)p\\
 V&32R/63+3088p/3969&-8R/15-112p/125
\end{array}
\]
\end{introtheorem}
\prf{three} The statements use the journal versions \cite[5.6, 5.23, 5.24]{SA}. The earlier 2.6 follows by reducing precision.

\begin{introtheorem}[Sextic products]\label{D}
Take $p>5$, $d=6$, $p\nmid bq$, $\psi=(h/p)$, and the following data.
\[
\begin{array}{r|rrrr}
q&b&A&B&h\\\hline
19&-96^3&342&25&-6\\
43&-960^3&5418&263&-15\\
67&-5280^3&261702&10177&-330\\
163&-640320^3&545140134&13591409&-10005
\end{array}
\]
With $a=B/A$ compute in $\mathbb Q$ and simplify before reduction
\[
 \Delta=2cz-2(1-z)a^2,\quad W=\Delta+2(1-z)a-1,\quad
 E=-q\left(1-\frac{1-z}{cz}a^2\right).
\]
All the following congruences are modulo $p^3$. If $(p/q)=1$, take $4p=x^2+qy^2$, $Y=y^2$. Then
\begin{align*}
 S&\equiv x^2-2p-p^2/x^2,\qquad C\equiv EY+2p-\psi p^2,\\
 V&\equiv-qWY+\big(2W+4(1-z)a^2-2(1-z)a\big)p
          +\frac{W-\Delta}{q}\frac{p^2}{Y}.
\end{align*}
If $(p/q)=-1$, then $SV\equiv\Delta p^2$. In either case set $H=(1-z)a$ after cancellation. Then the following relations hold even when $p\mid A$.
\begin{align*}
 V&\equiv2cz(C+\psi p^2)-2H(p-S)-S\pmod{p^3},\\
 D&\equiv-2H(p-S)/(cz)-S/c+(2+1/c)C-\psi p\pmod{p^2}.
\end{align*}
\end{introtheorem}
\prf{sex} These formulas include the two products in \cite[5.35 and 5.36]{SA}. The split representation follows from class number one in the four maximal orders \cite[Ch.~1]{Cox}.

At $q=19$, \hyperref[gk19]{Proposition~\ref*{gkprop}} supplies a
second expression for the split unit root using quadratic residues.
For the inert floor-binomial table of \cite[Conjecture~5.34(ii)]{SA}, Proposition~\ref{der19} reduces all nine classes to one derivative identity. We prove it in Proposition~\ref{eval19} using the comparison in Lemma~\ref{tensor19} and the integral calculation of Proposition~\ref{fermat19}. The comparison uses the theorem of Blasius on Hodge classes on abelian varieties.

\section{Proof strategy and dependencies}
Our first calculation is polynomial. Division by a period occurs only after the split value has been identified as a unit. The cubic comparison instead extracts a coefficient from a Laurent series in an odd parameter. For the other bases we identify which earlier evaluations supply the missing moments.
\begin{center}
\begin{tikzpicture}
\node[basic](a) at (4.7,0) {Recurrence and boundary\\\S\ref{elim}};
\node[result](b) at (4.7,-1.55) {Theorem~\ref{A}};
\node[ext](c) at (0,-1.55) {Level six\\\cite{Be,MS}};
\node[ext](d) at (9.4,-1.55) {Earlier evaluations\\\cite{SY,MS,S26}};
\node[basic](e) at (0,-3.15) {Cubic comparison\\\S\ref{cubic}};
\node[basic](f) at (9.4,-3.15) {Three substitutions\\\S\ref{three}};
\node[basic](g) at (4.7,-3.15) {Sextic comparison\\Lemma~\ref{primesextic}};
\node[result](h) at (0,-4.75) {Theorem~\ref{B}};
\node[result](i) at (9.4,-4.75) {Theorem~\ref{C}};
\node[result](j) at (4.7,-4.75) {Theorem~\ref{D}};
\node[basic](k) at (0,-6.32) {Gauss sums\\Proposition~\ref{gkprop}};
\node[result](l) at (4.7,-6.32) {Split floor table\\\S\ref{gk19}};
\node[basic](m) at (9.4,-6.32) {Inert floor table\\Propositions~\ref{der19}, \ref{eval19}};
\draw[arr](k)--(l);\draw[arr](j)--(l);\draw[arr](l)--(m);
\draw[arr](a)--(b);\draw[arr](c)--(e);\draw[arr](d)--(f);
\draw[arr](b.south west)--(e.north east);\draw[arr](b.south east)--(f.north west);
\draw[arr](b)--(g);\draw[arr](e)--(h);\draw[arr](f)--(i);\draw[arr](g)--(j);
\end{tikzpicture}
\end{center}
Thin boxes denote calculations here and dashed boxes denote external results. Gray boxes indicate main results.

\section{Products and endpoints}\label{elim}
Set $a_k=g_k/N^k$, $F(v)=\sum_{k<p}a_kv^k$ and $\theta=v\,d/dv$. Then
\begin{equation}\label{rat}
 (k+1)^3a_{k+1}=(k+1/2)(k^2+k+c)a_k.
\end{equation}
\begin{lemma}\label{rec}
For the notation of Theorem~\ref{A} one has
\begin{align}
 2(1-z)ST&\equiv(1-z)K^2+zSK+cz(S^2-p^2),\label{product}\\
 C&\equiv2S+K/c-2(1-z)T/(cz)-\psi p^2,\label{cc}\\
 D&\equiv2(1-1/z)K/c-S/c+(2+1/c)C-\psi p,\label{dc}\\
 V&\equiv-4(1-z)T+(4z-2)K+(4zc-1)S.\label{vc}
\end{align}
The modulus is $p^3$ except in \eqref{dc}, where it is $p^2$.
\end{lemma}
\begin{proof}
For the first relation, following \cite[(14.1)]{MS}, put $G=\theta F$, $H=\theta^2 F$. Differentiate the polynomial
\[
 B(v)=(1-v)(2FH-G^2)-vFG-cvF^2 .
\]
By \eqref{rat}, $\theta B=2F(\theta^3-v(\theta+1/2)(\theta^2+\theta+c))F
=-2p^3a_p v^p F$. Since $B(0)=0$, integration in positive degrees gives $[v^{p+j}]B=-2p^3 a_pa_j/(p+j)$ for $0\le j<p$ and all lower coefficients zero. The $j=0$ term is the only one surviving modulo $p^3$. Lucas' theorem applied to the binomial factors gives $a_p\equiv a_1=c/2\bmod p$ (in signature six use $\binom{2k}k\binom{3k}k\binom{6k}{3k}$). Thus $B(z)\equiv-czp^2$, since $z^p\equiv z\bmod p$. The sign squares to one.

Write $s_k=\psi a_kz^k$. The recurrence at $k=p-1$ shows $s_{p-1}\equiv-\psi p^3\bmod p^4$ because its right multiplier reduces to $-c/2$. A prime on a sum means omission of this index. Divide the recurrence for $s_{k+1}$ in turn by $k+1,(k+1)^2,2k+1$ and sum $0\le k\le p-2$. Polynomial division gives the exact relations
\[
\begin{aligned}
 T&=z(T'+K'/2+cS'-cC'/2),\\
 K&=z(K'-S'/2+(c+1/2)C'-cD'/2),\\
 (4T+2K+S+V)/8&=z(T'+K'+cS')/2 .
\end{aligned}
\]
Indeed $8j^3/(2j-1)=4j^2+2j+1+1/(2j-1)$ also at $j=0$. Substituting $C-C'\equiv-\psi p^2$ and $D-D'\equiv-\psi p$ gives the result.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{A}]
Multiply \eqref{cc} and \eqref{vc} by $S$. In the first relation the $SK/c$ terms cancel on using \eqref{product}. In the second the new coefficient of $SK$ is $4z-2-2z=-2(1-z)$. This proves both identities. If $S$ vanishes modulo $p^2$ and $K$ is divisible by $p$, both $SK$ and $S^2$ disappear at the required precision.
\end{proof}
\begin{lemma}[Split specialization]\label{special}
Suppose $S\equiv L-2p-p^2/L$, $K\equiv a(p-S)\bmod p^3$ for units $L=4p-QY$, $Q,Y$ and integral $a$. Then the expressions for $C,V$ in Theorem~\ref{D} hold with $Q$ in place of $q$ everywhere.
\end{lemma}
\begin{proof}
Write $d_0=(1-z)a^2/(cz)$. Division in Theorem~\ref{A} gives
\[
\begin{aligned}
 C+\psi p^2&\equiv(1-d_0)(S+p^2/S)+2d_0p,\\
 V&\equiv WS+\big(4(1-z)a^2-2(1-z)a\big)p+\Delta p^2/S .
\end{aligned}
\]
Now $S+p^2/S\equiv 2p-QY$ and $p^2/S\equiv-p^2/(QY)$ modulo $p^3$. This proves the formulas without division by $1-z$.
\end{proof}

\section{The two cubic arguments}\label{cubic}

\subsection{A two-digit comparison in an odd coordinate}
We record the local argument used twice below. We use the canonical quotient $\phi$ on the ordinary locus with prime-to-$p$ level structure, as in \cite[\S4.3]{MS}. In the Tate parameter it acts by $q\mapsto q^p$. A prime-to-$p$ isogeny identifies the connected subgroups of order $p$, so the quotient commutes with the prime-to-$p$ correspondences used below. The identities are taken at the generic point of the special fibre and expanded there in a Laurent parameter. Congruences of the meromorphic functions involved can be checked at a cusp by injectivity of expansion in characteristic $p$, followed by division by $p$ and a second reduction.

Let $u$ be an integral local parameter reversed by an involution commuting with $\phi$. Write $U$ for its image at the conjugate centre and $\sigma$ for arithmetic Frobenius on an unramified field of coefficients. Thus $U$ is odd, $U\equiv u^p\bmod p$, and in each application we check that $U$ has at most a simple pole modulo $p^2$. For varying arguments $v_i$ let $F_i$ denote the unsigned period truncated through $p-1$. We use the following form of \cite[(N6.4)]{MS}, with $J_i$ local units:
\begin{equation}\label{commonE}
 E=(U'/p)^{-1}\equiv J_i F_i/J_i^\sigma(U)\pmod{p^2}.
\end{equation}
Here division by $p$ precedes reduction. To obtain it, write $q\,du/dq=J_i\Theta_i$ for the full period $\Theta_i$, allowing a rational unit factor. Differentiate $U$ at the cusp, cancel the common factor and use $\Theta_i/\Theta_i^\phi\equiv F_i\bmod p^2$. For an argument transported by a level involution take the derivative in the transported coordinate, since $\phi$ commutes with the involution.

Suppose one source has $F_1(0)=0\bmod p^2$ and $\bar F_1$ has order two. The ordinary quotient is never evaluated at the supersingular point. In the Laurent ring modulo $p^2$, $E$ is regular because the possible pole of $1/J_1^\sigma(U)$ has coefficient divisible by $p$ and is absorbed by $\bar F_1$. It is even and $E(0)=0$: in the product a pole could contribute to the constant only through the linear coefficient of $\bar F_1$, which is zero. If $\bar E=e_2u^2+\cdots$, then $U'=p/E$ gives $[u^{-1}]U=-p/e_2\bmod p^2$. Hence
\[
 UE\equiv-pu,\qquad U^nE\equiv0\quad(n\ge2)
\]
through degree two modulo $p^2$, including all negative degrees. Indeed terms below degree $p$ of $U$ are multiples of $p$ and $U^2$ starts at degree at least $p-1$ at this precision. Thus
\begin{equation}\label{commonJ}
 J_iF_i\equiv\sigma(J_i(0))E-pu\,\sigma(J_i'(0))
\end{equation}
in the same range. This tracks the term from the simple pole before taking any derivative at the centre.

Write $a_i=v_i'/v_i$, $d_i=J_i a_i$ and suppose $d_i^2=1-v_i$. Let
\[
 w_i=\left.\frac{J_i'}{J_i a_i}\right|_0,\qquad q_i=-\frac{v_i(0)}{2(1-v_i(0))}.
\]
All $a_i(0)$ will be units. In the next formulas the right hand factors without an argument are evaluated at zero. The constant, linear and quadratic coefficients of \eqref{commonJ} give
\begin{align}
 S_i&\equiv0,\qquad K_i\equiv-p\,\sigma(w_id_i)/d_i,\label{localK}\\
 \frac{J_i a_i^2}{\sigma(J_i)}\big(T_i+(q_i+w_i)K_i\big)
 &\equiv E''(0)\pmod{p^2}.\label{localT}
\end{align}
Indeed $a_i'/a_i^2=q_i-w_i$ by logarithmic differentiation. These identities concern unsigned moments, before applying any character.
\subsection{A degree-five correspondence}

Write $z_1=-4$, $z_2=4/125$, $w_1=4/15$, $w_2=4/33$. We detail the use of the modular inputs, since the two periods are linked at inert primes by a change of variable. For now $p>47$.
\begin{lemma}\label{jets}
For $i=1,2$, one has $K_i\equiv w_i(ep-S_i)$ modulo $p^3$ at split primes and modulo $p^2$ at inert primes. In the latter case
\begin{equation}\label{J}
 T_2\equiv\frac{100}{121}T_1+\frac{536}{3993}ep\pmod{p^2}.
\end{equation}
\end{lemma}
\begin{proof}
Here are the data for row 14 of \cite[\S14.3 and proof of Theorem 14.7]{MS}. Let
\begin{align*}
 X&=-3+4\sqrt5/3,\qquad P=x(1-x)(1-9x),\quad M=(1+3x)^2,\\
 t&=27x(1-x)^2/(1+3x)^3,\qquad m=(1/9-x)/(1-x),\\
 v_1&=4t(1-t),\quad v_2=v_1\circ m,\quad B=m'P(M\circ m)/(M(P\circ m)).
\end{align*}
At $X$ one has $v_i=z_i$, $B=-5/2$. Take $\alpha=(3+\sqrt{-15})/6$, the level-six period ratio with $x(\alpha)=X$. Let $g$ have rows $(3,-4),(6,-3)$. Its determinant is 15, $g^2=-15I$, and $g$ fixes $\alpha$ with derivative $-1$. Work on the intersection of the level-six group with its conjugate by $g$. The coordinate $u=(x-x\circ g)/2$ has $u_x(X)=1$ and $u\circ g=-u$. The two maps to $X_0(6)$ are interchanged by $g$, since $g^2$ is scalar. Their prime-to-$p$ level data can be seen on adjoining full level $90$, because the intersection contains the principal subgroup of that level \cite[p.~123]{MS}. The maps are \'etale off the cusps after adjoining this level, as $\Gamma_0(6)$ has no elliptic points. Thus the odd parameter and the quotient in \eqref{commonE} can be used on their common branch.

Here is a direct computation in characteristic zero of the second derivative of that branch. With $x=x(\tau)$ the Hauptmodul in \cite[\S4.2]{MS}, let
\[
 \Phi(x,y)=x^6+y^6+\sum_{i,j=1}^5 c_{ij}x^iy^j,\quad
 (c_{ij})=
 \begin{pmatrix}
 -1&20&-130&300&-195\\
 20&-440&2880&-5145&2700\\
 -130&2880&-18160&25920&-10530\\
 300&-5145&25920&-35640&14580\\
 -195&2700&-10530&14580&-6561
 \end{pmatrix}.
\]
Then $\Phi(x(\tau),x(5\tau))=0$. Indeed both arguments have degree six on $X_0(30)$, by the two degeneracy maps of degree $[\Gamma_0(6):\Gamma_0(30)]=6$. The total order of the poles is at most $72$. The check at the cusp through $q^{72}$ is the following finite identity. Compute $A$ by starting with $q$ and for $n=1,\dots,72$ multiplying by
\[
 \sum_{k\le72/n}(-1)^k\binom{4-8[2\mid n]-4[3\mid n]+8[6\mid n]}k q^{nk}
 \pmod{q^{73}} .
\]
This is the eta product of $x$. Putting $B_*=A(q^5)$ gives
$\sum_{i,j=1}^5 c_{ij} A^i B_*^j=-A^6-B_*^6\bmod q^{73}$ by convolution. A nonzero function with the indicated pole bound cannot have a zero of order at least $73$.

Factor $g=\left(\begin{smallmatrix}3&-2\\6&-3\end{smallmatrix}\right)
\left(\begin{smallmatrix}1&2\\0&5\end{smallmatrix}\right)$. The first matrix represents $w_3$, acting by $x\mapsto1/(9x)$ \cite[\S4.3 and the cusp action in \S4]{MS}. As $x(\tau+2)=x(\tau)$, the germ $y=x(g\tau)$ satisfies
\[
 Q(x,y)=(9y)^6\Phi(x,1/(9y))=0.
\]
At $(X,X)$ substitution gives $Q_x=Q_y$ and $\operatorname{Norm}_{\mathbb Q(\sqrt5)/\mathbb Q}Q_y=-2^{30}3^{10}5\cdot7^2$. Consequently $y_x=-1$ and implicit differentiation gives
\[
 u_{xx}(X)=\frac{Q_{xx}-2Q_{xy}+Q_{yy}}{2Q_y}(X,X)
           =\frac{45}{2}+\frac{399\sqrt5}{40}.
\]
This also checks the local branch in every characteristic used here.

Use primes for $u$-derivatives. Put
\[
 J_1=u_xP/M,\quad J_2=J_1/B,\quad a_i=v_i'/v_i,\quad d_i=J_i a_i .
\]
The choices of $J_i$ follow from \cite[(N6.2), (14.2)]{MS}. With $B_1=1$, $B_2=B$, the formula
\[
 \frac{J_i'(0)}{J_i(0)a_i(0)}
 =\frac{u_{xx}(X)+(\partial_x\log(P/(M B_i)))(X)}
        {(\partial_x\log v_i)(X)}
\]
now gives $4/15,4/33$, respectively. This verifies the constants of \cite[(14.5)]{MS} here without specializing at infinitely many primes. Direct substitution gives $d_i^2=1-v_i$, $a_1(0)/a_2(0)=10/11$ and $d_i(0)\in\sqrt5\,\mathbb Q^\times$. All these factors and $J_i(0)$ are units for $p>47$.

\emph{Split primes.} We describe the modular differentiation in \cite[pp.~119, 123]{MS}, using \cite[Proposition 5.1 and proof of Theorem 1.22]{Be}. Write $\Delta_{15}=\sqrt{-15}$ and $\beta=\alpha$ or $-1/(6\alpha)=(-3+\Delta_{15})/24$ for $i=1,2$. For the second period use the coordinate transported to $\beta$ by the level-six Fricke involution, as in \cite[(14.2)]{MS}. The full period $\Theta$ of level three has character $-1$ at the level-three Fricke involution. Use the following data of norm $Ep$.
\[
\begin{array}{c|ccc}
p&E&\lambda&\chi\\\hline
x^2+15y^2&1&x+y\Delta_{15}&1\\
3x^2+5y^2&3&3x+y\Delta_{15}&-1
\end{array}
\]
Choose an embedding or sign so that $\lambda$ is a unit. For $\beta=(u_0+\Delta_{15})/v_0$ write $\lambda=c_0\beta+d_0$ with $c_0=v_0y$, $d_0=\Re\lambda-u_0y$. Thus $3\mid c_0$, $E\mid d_0$, $c_0|\beta|^2=24y/v_0$ and $(c_0/E)\operatorname{Tr}\beta=2u_0y/E$ are integral. Since $p\nmid c_0$, the construction of \cite[\S14.3.2]{MS} applies. Explicitly put $c'=-c_0$, $d'=d_0+c_0\operatorname{Tr}\beta$ and choose $a',b'$ with $a'd'-b'c'/E=1$. The gcd is one by the norm equation (at $3$ in the second row use $3\nmid y$). The matrix with rows $(Ea',b'),(c',d')$ sends $\beta$ to $(\beta+h)/p$ for an integer $h$.

With dots denoting derivatives in the period ratio and $v$ the argument at that centre, put
\[
 \delta=\frac{v}{\dot v}\left(\frac{2}{\beta-\bar\beta}+\frac{\dot\Theta}{\Theta}\right).
\]
The involution gives $\ddot u/\dot u=-2/(\beta-\bar\beta)$ by differentiating twice in $u\circ g=-u$ (use the conjugate involution at the second centre). Since $J_i=\dot u/(2\pi i\Theta)$ in that coordinate, $\delta=-w_i$.
The Hecke root $p^2\Theta(\tau)/\Theta((\tau+h)/p)$ has value $\chi\lambda^2/E$ and logarithmic derivative with respect to $\log v$ equal to $(1-\bar\lambda/\lambda)\delta$, by the weight-two transformation law. To justify the derivative comparison explicitly put $t=v/108$ and let $Y$ be the root variable. By \cite[Proposition 5.1 and proof of Theorem 1.22]{Be}, for these level-three periods satisfying Assumption II, the Hecke polynomial divided by $Y^p$ has the form
\[
 A_p(t)Y+B_p(t)+p^3L_p(Y,t),\quad A_p\equiv1\bmod p,
 \qquad A_p(t) F(108t)+B_p(t)\equiv0\bmod p^3 .
\]
Here $L_p$ is integral and Laurent in $Y$, polynomial in $t$. Its two partial derivatives remain integral at the specified unit root. Implicit differentiation uses a unit denominator $A_p+p^3\partial_YL_p$. Thus the derivative of the root is congruent to the derivative of $-B_p/A_p$, which agrees modulo $p^3$ with the derivative of the truncation by the polynomial congruence above. Euler differentiation is unchanged by the scaling. Consequently
\[
 K_i\equiv(\chi\lambda^2/E)(1-\bar\lambda/\lambda)(-w_i)
 \equiv w_i(\chi p-S_i)\pmod{p^3}.
\]
Here $\chi=e$.

\emph{Inert primes.} By \cite[Theorem 14.4]{MS} the source value vanishes modulo $p^2$. Modulo $p$ the source is the square of the Gauss truncation in $t$ by \cite[(N6.8)]{MS}. Its root in $t$ before squaring is simple by the Gauss equation, since the degree is less than $p$ and $t(1-t)t_x$ is a unit. To check the pole condition write $A_p^*(x)$ for the truncated Zagier C period of \cite[(N6.3)]{MS} and $G_p(t)$ for the truncated Gauss period. The quotient identities there give
\[
 1+3x^\phi\equiv(1+3x)A_p^*(x)/G_p(t)\pmod{p^2}.
\]
After subtracting $1+3x^p$, the numerator is divisible by $p$. Hence only the simple zero of $\bar G_p$ can occur in the denominator of the first correction. Taylor expansion in the \'etale coordinate above gives the same bound on $U$. Equation \eqref{commonE} applies to both arguments by \cite[(N6.3)--(N6.4), (14.2)]{MS}. As $(5/p)=-e$, \eqref{localK} gives $K_i\equiv epw_i\bmod p^2$. Since $J_1(0)/J_2(0)=-5/2$ is rational, \eqref{localT} gives
\[
 T_2\equiv\frac{100}{121}\big(T_1+(2/5+4/15)K_1\big)
             -(-2/121+4/33)K_2.
\]
Inserting the slopes gives \eqref{J}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
At split primes apply Lemma~\ref{special} to the temporarily signed pair $\psi=e$. Indeed \cite[Theorem 14.4]{MS} gives $eS_i\equiv L-2p-p^2/L$ with $L=4mx^2=4p-60Y$. Lemma~\ref{jets} gives the required first moments. For clarity, the rational substitutions $Q=60$, $c=2/9$ give
\[
\begin{array}{r|rrr}
 z&-Q(1-d_0)&-QW&(W-\Delta)/Q\\\hline
 -4&-84&148/3&1/36\\
 4/125&60&3508/75&-287/22500
\end{array}
\]
where $d_0$ is as in Lemma~\ref{special}. Multiplying back by $e$ yields the two $C_i,V_i$. In \eqref{dc} the multipliers of $K_i$ are $45/4,-1089/4$ and that of $C_i$ is $13/2$. These give the entries for $D_i$.

For inert primes the evaluation of $T_1$ in \cite[p.~121, (9.3)]{MS} is
$c_{p\bmod30}\binom nj^2/(450\cdot5^n)$ modulo $p$. Equation \eqref{cc} gives $C_1\equiv 9K_1/2+45T_1/4\bmod p^2$, hence the first residue. To obtain the remaining entries use
\[
 T_1\equiv4C_1/45-2K_1/5,\quad
 C_2\equiv9K_2/2-1089T_2/4 .
\]
After substituting \eqref{J} and the slopes these give $C_2\equiv-20C_1-12ep$. Eliminate $T$ in \eqref{vc} by \eqref{cc} to get $V\equiv2czC-2(1-z)K$ whenever $S\equiv0\bmod p^2$. This and \eqref{dc} give all remaining claims.

For $p\le47$ the following direct calculation completes the proof. For each base begin with $s=1$. For $k=0,\ldots,p-1$ add $s/(k+1),s/(k+1)^2,s/(2k-1)$ to three accumulators. Before the next iteration replace $s$ by $sz(k+1/2)(k^2+k+c)/(k+1)^3$ in $\mathbb Q$. Reducing the resulting fractions gives the table at the precisions of the statement. Substitution into the right sides gives the same residues, using $C_1$ modulo $p$ for the binomial check at inert primes.
\[
\begin{array}{r|rrr|rrr}
p&C_1&D_1&V_1&C_2&D_2&V_2\\\hline
7 & 19&15&2&26&29&30 \\
11 & 74&74&86&104&60&100 \\
13 & 48&0&49&67&78&64 \\
17 & 4618&287&418&4570&83&4053 \\
19 & 6452&265&195&6596&86&1641 \\
23 & 11704&82&1764&11512&357&8285 \\
29 & 334&373&418&396&138&452 \\
31 & 28808&865&814&28952&757&19652 \\
37 & 747&138&855&1044&52&196 \\
41 & 975&290&57&1164&473&201 \\
43 & 1476&435&343&1397&1147&1037 \\
47 & 101632&34&101684&101440&2183&3913 \\
\end{array}
\]
This includes $11$, at which a slope denominator vanishes, and $13$, excluded from \cite[Theorem 14.4]{MS}.
\end{proof}

\section{Three applications of known moment evaluations}\label{three}
\subsection{The inert comparison at discriminant \texorpdfstring{$-7$}{-7}}
We give a modular verification of the two inert rows of \cite[(9.3), Proposition 9.4]{DT} at the precision required here. This separates the present application from questions about crystalline normalization or higher digits. Let $p>23$ and $(p/7)=-1$. Add the auxiliary signature two with $N=64$, $g_k=\binom{2k}k^3$, $c=1/4$ and $b=1$. Both \eqref{rat} and Lemma~\ref{rec} hold in this signature by the same proof. In the notation of \cite[\S4, treatment of Conjecture 6.3 and \S4.11]{MS} use
\[
 w=-7(1+u)/(1-u),\qquad
 j=\frac{(w^2+13w+49)(w^2+5w+1)^3}{w}.
\]
This is the level-seven coordinate with Fricke action $w\mapsto49/w$, hence $u\mapsto-u$. At $u=0$ we have $j=-3375$, $j'=-85050$ and $j''=-2052540$. Use the three local lifts
\[
\begin{array}{c|c|c|c}
 i& j &t_i(0)&v_i\\\hline
 2&256(1-t_i+t_i^2)^3/(t_i(1-t_i))^2&(1+3\sqrt{-7})/2&4t_i(1-t_i)\\
 4&64(1+3t_i)^3/(t_i(1-t_i)^2)&-1/63&4t_i(1-t_i)\\
 6&1728/t_i&-64/125&t_i
\end{array}
\]
The maps are \'etale here: $j$ and $j-1728=-5103$ are units, and $j'(0)$ is a unit. All auxiliary levels are prime to $p$. In particular the local coordinate on the level-seven curve suffices for parity of $U$ even if the involution changes the choice of lift.

For the source, the truncated signature-two period is the square of the truncated Legendre period modulo $p^2$ by \cite[(N6.8)]{MS}. At $j=-3375$ the curve has complex multiplication of discriminant $-7$ and supersingular reduction by Deuring's criterion \cite[\S4, treatment of Conjecture 6.3]{MS}. Thus the Legendre truncation vanishes modulo $p$ at this centre, and its zero is simple by the Gauss equation. In particular the source vanishes modulo $p^2$ at the centre and has order two modulo $p$ as a function of $u$. The pole bound follows from \cite[(4.1)]{MS}: the correction to $t_2^p$ modulo $p^2$, divided by $p$, has the Legendre truncation as denominator modulo $p$. The \'etale changes just checked preserve this bound.

For signatures two and four take $J_i=t_i(1-t_i)/t_i'$. For signature six use $J_6=v_6\sqrt{1-v_6}/v_6'$. These give \eqref{commonE} by the period and quotient formulas \cite[(N6.2)--(N6.4), (4.3), Lemma 4.2, \S4.11]{MS}. In signature two the constant $1/2$ in the Tate derivative cancels. In signature six the square root at the image is conjugated by $\sigma$: the quotient squared is fixed by (4.3) there and its reduction by (4.5) there. The ratio of a local square root to its transformed value has that reduction, and is unchanged by negating the root on both sides. The factor $J_i$ consequently uses the same choice in its numerator and Frobenius transform.

The constants of \eqref{localK}--\eqref{localT} are as follows. All evaluations are at $u=0$.
\[
\begin{array}{c|rrrr}
 i&a_i&J_i&q_i&w_i\\\hline
 2&21&-\sqrt{-7}/7&32/63&8/21\\
 4&-65/3&-1/21&128/4225&8/65\\
 6&-126/5&-\sqrt{105}/210&32/189&8/63
\end{array}
\]
To check the table write $j=b_i(t_i)$ and use $t_i'=j'/b_i'$, $t_i''=(j''-b_i''(t_i')^2)/b_i'$, then $w_i=q_i-a_i'/a_i^2$. In particular $d_i^2=1-v_i$. Inertness gives $\sigma(\sqrt{-7})=-\sqrt{-7}$ and $\sigma(\sqrt{105})=-f\sqrt{105}$. For the unsigned sums this gives
\[
 K_2=8p/21,\qquad K_4=-8p/65,\qquad K_6=f\,8p/63\pmod{p^2}.
\]
In signature two $C_2\equiv R\bmod p^2$, since the omitted terms have a cubed binomial divisible by $p^3$ and lose at most one digit. Thus \eqref{cc} gives $T_2\equiv8R/63-32K_2/63$. Put $B_*=T_2+(q_2+w_2)K_2$. Equation \eqref{localT} now reads
\begin{align*}
 T_4&\equiv-(63/65)^2B_*-(q_4+w_4)K_4,\\
 fT_6&\equiv(5/6)^2B_*-(q_6+w_6)fK_6\pmod{p^2}.
\end{align*}
These are precisely the last two entries of the inert input table below, with the twist already applied in the last entry.

\subsection{Substitution and finite exceptions}
\begin{proof}[Proof of Theorem~\ref{C}]
For $p>7$ we give the precise input for each substitution. At $-3969$ set $p=13$ aside. At split primes write $L=4x^2$ in all three rows. The evaluations in \cite[Theorems 1.7, 1.8, 1.16]{SY} give $S\equiv L-2p-p^2/L$. For the split $K$ values at $648,-3969,-3375$ use \cite[Theorems 6.2, 6.5, 5.9]{S26}, respectively. The stronger height and weight results of \cite[Theorem D, \S9.9]{DT} and \cite[Theorem G]{FB} are unnecessary for this substitution. In the notation $K=a(p-S)$ modulo $p^3$ the entire input for Lemma~\ref{special} is
\[
\begin{array}{r|rrrrr}
 b&z&c&a&Q&-Q(1-d_0)\\\hline
648&32/81&3/16&1/7&16&-40/3\\
-3969&-256/3969&3/16&8/65&28&-196/3\\
-3375&-64/125&5/36&8/63&28&-188/5
\end{array}
\]
Here $Y=y^2$ also in the first row. Apply Lemma~\ref{special} for $C,V$ and insert $K\equiv a(2p-L)$, $S\equiv L-2p$ into \eqref{dc}. In the first row rewrite $16Y=4p-4X$, $p^2/Y\equiv-4p^2/X\bmod p^3$. This gives the split tables.

In the inert cases the input modulo $p^2$ is $S=0$ and
\[
\begin{array}{r|cc}
 b&K&T\\\hline
648&-p/7&9A/98-9p/343\\
-3969&-8p/65&-504R/65^2-32256p/65^3\\
-3375&8p/63&50R/567+752p/11907
\end{array}
\]
At $648$ the complete inert input already occurs in \cite[(2.21), Theorems 2.10 and 3.9]{S22}. The same work gives $C,D$ through $p-2$ modulo $p^2$ and $V$ through $p-1$ modulo $p^2$ \cite[Theorems 2.10, 4.9 and 5.10]{S22}. The endpoint of $D$ changes its linear term by $-p$. For the two negative bases we used the preceding modular calculation, recovering \cite[Proposition 9.4]{DT} by a different route. In the last row the twist is already included. Now substitute
\[
 C\equiv K/c-2(1-z)T/(cz),\quad
 D\equiv 2(1-1/z)K/c+(2+1/c)C-\psi p,\quad
 V\equiv2czC-2(1-z)K .
\]
For example in the middle row the multiplier of $T$ in $C$ is $4225/24$, giving $-21R$. Its linear correction together with $K/c$ is $-64p/3$. This gives the displayed inert table.

The finite summation rule of \S\ref{cubic} with the new $z,c$ gives the residues below for the remaining pairs. The extra inert primes $17,19$ in each negative row and $13$ at $-3375$ are included because the local comparison above was made for $p>23$. The moduli are $p^2$ except that $C,V$ use $p^3$ in the first row.
\[
\begin{array}{r|r|rrr}
 p&b&C&D&V\\\hline
 5&648&55&13&57\\
 7&648&25&13&40\\
 5&-3969&18&2&13\\
13&-3969&157&68&80\\
17&-3969&184&97&240\\
19&-3969&354&240&253\\
13&-3375&30&55&98\\
17&-3375&159&266&88\\
19&-3375&158&21&45\\
\end{array}
\]
They agree with Theorem~\ref{C}.
\end{proof}
For the negative bases this uses the revised coefficients $4204$ and $5084$ in the split $V$ entries of \cite[5.23, 5.24]{SA}. In particular the statements do not imply the corresponding erroneous coefficients of \cite[2.23, 2.24]{SC}. The inert formulas for $C,D$ at $-3375$ also follow the later version.

\section{Four sextic rows}\label{sex}
For these four applications the prime-length assertion suffices.
We give a direct proof starting from the digit and elliptic constructions
of \cite[\S\S2,4,6]{DT} and the maps of \cite[\S28.2]{MS}. In
particular we will not require the arbitrary-endpoint comparison at
the branch fibres in \cite[Theorem 28.1]{MS}.

\begin{lemma}[The two required moments]\label{primesextic}
With the signs of Theorem~\ref{D} one has
\[
 AK+BS\equiv Bp\pmod{p^3},\qquad
 S\equiv \begin{cases}
 x^2-2p-p^2/x^2\bmod p^3 &(p/q)=1,\\
 0\bmod p^2 &(p/q)=-1 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
The split value of $S$ is \cite[Theorems 1.19--1.22]{SY}.
First suppose $p>7$ and $z(1-z)$ is a unit. Set $w=1/b$,
$t^2=1-z$, $\tau=(1-t)/2$ and $\alpha=(1+\sqrt{-q})/2$.
Both $t$ and $\alpha$ lie in the unramified quadratic extension
of $\mathbb Q_p$ or its ground field. Use
\[
 E_t:\ Y^2=x^3-x/48+t/864,\qquad
 \eta=dx/Y,\quad \xi=x/t,\quad \theta=z\,d/dz .
\]
The discriminant is $z/1728$, a unit. Direct reduction modulo
exact differentials gives $\nabla_\theta\eta=(-1/12+\xi)\eta$.
In fact for $P=-1/48$, $Q=t/864$ the coefficients $u,v$ of
$(u+vx)\eta$ solve
$4Pu-6Qv=0$, $6Qu+4P^2v/3=-\theta Q$.
Indeed subtract $(u+vx)\eta$ from $-(\theta Q)dx/(2Y^3)$ and
use the differential of $(-4Pv/3+2ux-2vx^2)/Y$.

\smallskip\noindent\emph{Endomorphism and its two eigenspaces.}
Put $m=\alpha\bar\alpha$, $P_0=P/t^2$, $Q_0=Q/t^3$.
Here is an exact certificate for each endomorphism in
\cite[(28.2)]{MS}. Form monic polynomials $U,J$ of degrees $m,m-1$
in an indeterminate $X$ over $\mathbb Q(\alpha)$ and put $\rho=-[X^{m-2}]J$.
The tests, with $R=U/J$, are
\[
 \begin{split}
 &\gcd(U,J)=1,\qquad R=X+O(X^{-1}),\\
 &(X^3+P_0X+Q_0)(U'J-UJ')^2
   =J(U^3+\alpha^4P_0UJ^2+\alpha^6Q_0J^3),\\
 &\ell=-1/12-\rho/(\alpha^2-m)=-B/(2A),\qquad
 d_0^2=-qt^2/h .
 \end{split}
\]
To reproduce the tests start with $L=1$. For $j=2,\dots,2m-1$
add to $L$ the monomial $s^j$ times
\[
 \frac{[s^j]\{(1+P_0s^2+Q_0s^3)(L-sL')^2
        -L^3-\alpha^4P_0s^2L-\alpha^6Q_0s^3\}}{2j+1}.
\]
This is successive cancellation, since the new coefficient enters
the braces with multiplier $-(2j+1)$. Solve the $m-1$ linear equations
$[s^j]ML=0$ for $m<j<2m$ with $M=1+\sum_{i=1}^{m-1}b_i s^i$.
Reverse $M$ in degree $m-1$ and $ML\bmod s^{m+1}$ in degree $m$
to obtain $J,U$. Euclidean division and coefficient comparison through
degree $4m-1$ give gcd one and zero residual in all four cases.
The intermediate values are
\[
 \begin{array}{r|rrr}
 q&m&\ell&d_0\\\hline
 19&5&-25/684&57/32\\
 43&11&-263/10836&2709/1600\\
 67&17&-10177/523404&43617/96800\\
 163&41&-13591409/1090280268&90856689/711822400
 \end{array}
\]
The point map $(x,Y)\mapsto(tR(\xi)/\alpha^2,R'(\xi)Y/\alpha^3)$
extends to the smooth projective curve and fixes its origin. It is
an endomorphism of degree $m$, carrying $\eta$ to $\alpha\eta$
by pullback. Before rescaling it is normalized at infinity. The
sum of the nonzero kernel abscissas in the coordinate $\xi$ is
$\rho$, by the pole multiplicities in $J$. V\'elu's formula
\cite{Velu84} expresses $R(\xi)$ as $\xi$ plus the sum of
the translated abscissas less the kernel abscissas. Translation
acts trivially on first cohomology, so $[R(\xi)\eta]=[(m\xi-\rho)\eta]$.
Hence $\xi\eta$ pulls back to $(\bar\alpha\xi-\rho/\alpha)\eta$,
and $\nu=\nabla_\theta\eta-\ell\eta$ spans the $\bar\alpha$-line.

\smallskip\noindent\emph{Comparison and normalization.}
We spell out the identification needed from \cite[Lemmas 6.1,
6.3 and 6.4]{DT}. Write $H(X)=(X+1/2)(X^2+X+c)$,
$K_u Q=X^3Q-NuH(X)Q(X+1)$. For $1-Nu$ a unit the
remainder of degree below three is a contraction on $\Zp\langle X\rangle$
by descending division, since the pivot is $1-Nu$. Let $\Phi_i$
interpolate $g_{pj+i}/g_j$ at $X=j$ for $0\le i<p$. The estimates
of \cite[Lemma 2.2 and Corollary 2.5]{DT} give
\[
 \Phi_0\in1+p^3X\Zp\langle X\rangle,\quad
 v_p([X^j]\Phi_0)\ge j/2,\quad
 v_p([X^j](\Phi_i/\Phi_0))\ge j .
\]
Use the rows $r=0,1,2$ obtained by reducing
$\sum_{i<p}w^i\Phi_i(X)(pX+i)^r$ at $u=w^p$ to form $F(w)$.
In the frame $e_r=\nabla_\theta^r(\eta^2)$ the connection is
the companion matrix $M(z)$ of $\theta^3-zH(\theta)$, by
\cite[Lemma 6.3]{DT}. The row for $X^{j+1}$ is the logarithmic
derivative of the row for $X^j$ plus its product with $M$.
Its denominator divides $(1-Nu)^{j+1}$ and the integral numerator
has degree at most $j+1$. Thus $F$ converges even when
$|w|_p\le p^\epsilon$, $|1-Nw|_p\ge p^{-\epsilon}$ for
$2p\epsilon<1/2$. In fact $|1-Nw^p|_p\ge p^{-p\epsilon}$
by the binomial theorem. Differentiating the digit sum, the operator
$\theta+pX$ on its output inserts $pX+i$ into each term. Reduction
of $K_w Q$ on the input vanishes on the output since consecutive
terms telescope to $p^3K_{w^p}(\Phi_0(X)Q(pX))$. Consequently
\[
 \theta F=M(z)F-pFM(Nw^p).
\]
The inverse of the geometric symmetric square obeys the same
equation over the $\tau$-line, for the Frobenius lift given by
\[
 1-2\tau^\sharp=t^p\left(\frac{1-Nw^p}{(1-Nw)^p}\right)^{1/2}.
\]
The binomial root is one modulo $p$. The projective smooth model
over the lift of $\tau(1-\tau)\ne0$ supplies both an overconvergent
direct image and its crystalline specialization
\cite[Theorem 3.1]{Etesse84}. For the uniqueness criterion of
\cite[Lemma 2.3.6 and Remark 2.3.7]{Ked84} the four deleted
points $0,1,1/2,\infty$ have distinct reductions. Taylor transport
trivializes the connection on a good open unit disc and permits
this change of lift. The underlying Gauss equation at $0,1$
has exponents $0,0$, and at infinity $1/6,5/6$, so the symmetric
square is regular singular with $p$-integral exponents, allowing
integer shifts at the apparent puncture. At $0$ and $1$ the simple
poles of the Wronskian force nontrivial unipotents. A common fixed
line would give eigenvalue one at infinity. Their powers therefore
generate a Zariski dense subgroup of $\mathrm{SL}_2$, whose symmetric
square is irreducible. This proves absolute irreducibility in
characteristic zero, since any rational submodule over an extension
would be defined over a finitely generated subfield embeddable
in $\mathbb C$. Thus $F$ is a constant times the inverse symmetric
square. No ordinarity assumption enters this argument.

Close the lift by multiplying the unreduced rows by $(w^p/w)^X$
and reducing at $w$. This is Taylor transport, since the logarithmic
derivative recurrence above gives the Taylor coefficients of the
reduced monomials. Denote the closed matrix by $F_0$. Its column
of index zero is $\psi(S,K,T)^{\rm t}$ modulo $p^3$, and
$[e_0 F_0]_2\in p^2\Zp$. Indeed the multiplying exponential has
coefficient valuations $\ge j-v_p(j!)$ and constant one. In all
three products the coefficients of degrees $1,2,\ge3$ have
valuations at least $1,2,3$, respectively. The first three
coefficients survive unchanged modulo $p^3$ by contraction.

To fix the scalar write
\[
 \Gamma(v)=\begin{pmatrix}
 -cv&-v/2&1-v\\-v/2&-(1-v)&0\\1-v&0&0
 \end{pmatrix}.
\]
By \cite[Lemma 6.1]{DT} the closed matrix satisfies
$F_0^{\rm t}\Gamma(z)F_0=p^2\Gamma(z)$.
For clarity, $\theta\Gamma+M^{\rm t}\Gamma+\Gamma M=0$
follows by matrix multiplication. The same identity before
closing has $\Gamma(Nw^p)$ on the right. At zero the transfer
is upper triangular with rows $(1,u,v),(0,p,pu),(0,0,p^2)$,
where $u,v$ are the first two positive coefficients of $\Phi_0$.
The reflection $\Phi_0(X)\Phi_0(-X)=1$ in the proof of that
lemma gives $2v=u^2$. This proves the identity at zero, and a
first nonzero difference in degree $j>0$ is impossible by
horizontality since $M(0)$ is nilpotent. Transport preserves
the form. Likewise the trace equation for the determinant gives
\[
 \det F(w)=p^3(1-Nw)^{3(p-1)/2}
 \left(\frac{1-Nw^p}{(1-Nw)^p}\right)^{3/2}
\]
with value $p^3$ at zero. Its value at the Teichm\"uller lift of
$w$ is $\delta p^3$, $\delta=((1-z)/p)$, since the square is
$p^6$ there and the binomial factor reduces to one. This is also
$\det F_0$ by conjugation through Taylor transport.

\smallskip\noindent\emph{Application to the mixed line.}
The endomorphism extends by good reduction
\cite[Proposition 5.7.26 and Theorem 5.7.30]{Poonen84}, even
if $p=m$. By naturality, relative Frobenius intertwines its
conjugate with it. The two lines are preserved for
$\varepsilon=(-q/p)=1$ and exchanged otherwise. Indeed the
eigenvalue on the conjugate differential is the Frobenius
conjugate of $\alpha$. In the bases of products of $\eta,\nu$
this is a diagonal or antidiagonal action up to the common
scalar. The changes of basis agree on both sheets, since
\[
 e_0=\eta^2,\quad e_1=2\ell e_0+2\eta\nu,\quad
 e_2=2(\nabla_\theta\eta)^2+\frac{z}{1-z}
       \left(\frac12e_1+\frac c2e_0\right).
\]
In particular the row $L=(B,A,0)$ represents $2A\eta\nu$
and $LF_0=\gamma L$. As $L\Gamma(z)^{-1}L^{\rm t}
=-A^2/(1-z)\ne0$, inversion of the form identity yields
$\gamma^2=p^2$. The determinant in the product basis equals
$\varepsilon\gamma^3$. Thus $\gamma=\delta\varepsilon p=\psi p$
by the certificate for $d_0$. The first column gives the affine
congruence. At an inert prime $e_0F_0$ is proportional to $\nu^2$.
The latter has integral coordinates with last entry $1/2$, since
$p\nmid A$ off the branch fibres by the factorizations below.
Thus $[e_0F_0]_2\in p^2\Zp$ implies $S\equiv0\bmod p^2$.

Finally the only regular pair with $p=7$ is $q=19$.
Here $\psi=1$, $4p=3^2+19$, and $(S,K)=(142,288)\bmod343$.
For the seven remaining pairs the table below gives the unsigned
$S$ and the corresponding unsigned $K$ entries in order are
\[
 258,\quad 209,\quad13047,\quad258,\quad1033,\quad6149,\quad68924 .
\]
All are obtained by summing
$(1,k)(6k)!/((3k)!(k!)^3b^k)$ for $0\le k<p$ with exact
integer factorial division before reduction. Substitution gives
both assertions. This exhausts the domain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
Apply Lemma~\ref{primesextic}.
If $p\nmid A$ we may divide the first congruence by $A$. At split primes apply Lemma~\ref{special} with $Q=q$ since $x^2=4p-qY$. At inert primes use Theorem~\ref{A}. For the two central rows the resulting split coefficients are displayed here to compare with the original questions.
\[
\begin{array}{r|rrrr}
 q&E&[Y]V&[p]V&[p^2/Y]V\\\hline
43&-1867778/5&140501/3600&-4384321/2304000&-10751/512000\\
67&-310714322/5&13501789/217800&-736842481/383328000&-1172519/85184000
\end{array}
\]
Here brackets refer to the three terms of the displayed expression for $V$. In increasing order of $q$ the simplified product factors are
\[
 \Delta=-\frac{985}{87552},\quad-\frac{933889}{198144000},\quad
 -\frac{155357161}{51365952000},\quad
 -\frac{277089597908329}{222883324273152000}.
\]
Factoring $A$ leaves only the following admissible prime divisors, all inert by Euler's criterion. The same rational iteration as above, with $c=5/36$, gives the \emph{unsigned} residues modulo $p^3$ below. The product is unaffected by the common twist.
\[
\begin{array}{rr|rrr}
 q&p&\psi S&\psi V&SV\\\hline
43&7&196&222&294\\
67&7&147&173&49\\
67&31&5766&13601&13454\\
163&7&196&222&294\\
163&11&1210&251&242\\
163&19&5415&4356&6498\\
163&127&1661287&637847&2016125
\end{array}
\]
In each case the last column is $\Delta p^2$ modulo $p^3$, with $\Delta$ taken after cancellation. This proves the claimed extension across these primes. In fact $(1-z)/A$ is integral at every admissible prime. In order of increasing $q$, the numerators of $1-z$ in lowest terms are
\[
 3^3\cdot19,\quad 3^5\cdot7^2\cdot43,\quad 3^3\cdot7^2\cdot31^2\cdot67,\quad
 3^3\cdot(7\cdot11\cdot19\cdot127)^2\cdot163.
\]
Thus $(1-z)K\equiv H(p-S)\bmod p^3$ also on the exceptional fibres. Eliminate $T$ between \eqref{cc} and \eqref{vc} and use \eqref{dc} to obtain the last two relations.
\end{proof}
The $q=43$ result includes \cite[2.35]{SC} by reduction. The cases $q=43,67$ give \cite[5.35, 5.36]{SA}, crediting \cite[Theorems 5.3 and 5.4]{S26} for the earlier split $C$ evaluations with the last term omitted. That term is $-\psi p^2$ modulo $p^3$. The older 2.36 includes $p=11$ although $11\mid5280$. At $k=10$ the numerator has valuation three and the base power valuation thirty. For $k<10$ the valuation is at least $-27$, strictly greater than $-27$ at $k=9$ since the numerator is divisible by 11. The odd denominator at $k=6$ costs one digit but still leaves valuation above $-27$. Thus both factors have valuation $-27$ and their product has valuation $-54$, whereas the proposed right side has valuation $-1$. The unit-base restriction is necessary.

For $q=163$ the split $S,C$ entries recover the two statements of \cite[5.37]{SA}. The split reciprocal sums at $q=19,163$ with the last term removed are credited to \cite[Theorems 5.2 and 5.5]{S26}. For $q=19$ we have $H=75/1024$ and $E=-394$. Thus in the split case
\begin{align*}
 D&\equiv6772Y-(536+\psi)p\pmod{p^2},\\
 V&\equiv1183Y/72-4273p/2304-23p^2/(512Y)\pmod{p^3}.
\end{align*}
At $p=5$ the split $S,C,V$ residues are directly $91,91,4$ modulo 125 and $D=12$ modulo 25, as given by $Y=1$. At inert primes the last two relations of Theorem~\ref{D} give
\[
 C\equiv-9216V/5-270p,\qquad D\equiv46C/5+(540-\psi)p\pmod{p^2}.
\]
\subsection{Quadratic-residue gamma products and the floor table}\label{gk19}
We now prove the remaining split evaluation in
\cite[Conjecture 5.34(i)]{SA}. We first treat six discriminants
at once. Write $Q_q$ for the representatives in $\{1,\dots,q-1\}$
of the nonzero squares modulo $q$. For $p>3$ prime, $p\ne q$, set
\[
 U_q(p)=\prod_{a\in Q_q}\Gamma_p(a/q),\qquad
 n_a=\lfloor ap/q\rfloor,\qquad
 W_p=-(p-1)!,\quad \varepsilon=(p/q).
\]
Here $\Gamma_p$ is Morita's continuous extension of
$(-1)^n\prod_{0<j<n,\ p\nmid j}j$ at positive integers.

\begin{proposition}\label{gkprop}
For $q\in\{7,11,19,43,67,163\}$ put $m=(q-3)/4$. At either sign,
\[
 U_q(p)^{2\varepsilon}\equiv
 W_p^{2m}\prod_{a\in Q_q}\left(n_a!
  \prod_{j=1}^{n_a}\left(1-\frac{pa}{qj}\right)\right)^{-2}
 \pmod{p^3}.
\]
If $\varepsilon=1$, write $4p=x^2+qy^2$. Then
\[
 U_q(p)^2+p^2/U_q(p)^2=x^2-2p,\qquad
 U_q(p)^2\equiv x^2-2p-p^2/x^2\pmod{p^3}.
\]
\end{proposition}
\begin{proof}
The sums $\sum_{a\in Q_q}a/q$ are respectively $1,2,4,10,16,40$,
as one checks by reducing the first $(q-1)/2$ positive squares.
Each equals $m$. Suppose first that $p$ splits and put
$f=\operatorname{ord}_q(p)$, $P=p^f$. Let $\omega$ denote the
Teichm\"uller character of $\mathbb F_P^\times$ and choose a
primitive $p$th root $\zeta$ in a fixed $p$-adic embedding.
For one representative $a$ of each orbit of multiplication by $p$
on $Q_q$ take
\[
 g_a=\sum_{u\in\mathbb F_P^\times}
       \omega(u)^{-a(P-1)/q}\zeta^{\operatorname{Tr}_{\mathbb F_P/\mathbb F_p}(u)}.
\]
Changing variables by Frobenius shows $g_{pa}=g_a$.
The Gross--Koblitz formula \cite{GK84}, with
$\pi^{p-1}=-p$ and $\pi\equiv\zeta-1\bmod\pi^2$, gives
\[
 g_a=-\pi^{(p-1)\sum_{i=0}^{f-1}\{ap^i/q\}}
 \prod_{i=0}^{f-1}\Gamma_p(\{ap^i/q\}).
\]
Here braces mean fractional parts. The exponent is integral
because multiplication by $p$ permutes each orbit modulo $q$. Multiplication over the orbits gives
\[
 \beta=\frac{\prod_{\rm orbits}g_a}{(-p)^m}
       =(-1)^{|Q_q|/f}U_q(p).
\]

We verify the field and integrality of this element. It belongs
to $\mathbb Q(\zeta_q,\zeta)$. Automorphisms on $\zeta_q$ indexed
by squares permute the orbits. An automorphism $\zeta\mapsto\zeta^v$
acts on each Gauss sum by the inverse character at $v\in\mathbb F_p^\times$.
If $f>1$, then $q\mid(P-1)/(p-1)$, so this restriction is trivial.
If $f=1$, the product of the multipliers is one because
$\sum_{a\in Q_q}a=mq$. Thus $\beta$ lies in the quadratic subfield
$\mathbb Q(\sqrt{-q})$. Every complex absolute value of $g_a$ is
$\sqrt P$ by character orthogonality. Consequently
$\beta\bar\beta=p^{|Q_q|-2m}=p$. Each Gauss sum is integral, so
denominators of $\beta$ can occur only above $p$. The chosen
embedding gives a unit by the gamma product, and its conjugate
has valuation one by the norm. This proves integrality.
The integer $(x+y\sqrt{-q})/2$ also has norm $p$. Its ideal and
that of its conjugate are the two primes above $p$, and the only
units are $\pm1$. Thus $\operatorname{Tr}(\beta)^2=x^2$.
Squaring the trace and reducing first modulo $p$ and then modulo
$p^3$ proves the split identities.

For both signs we use the following elementary evaluation for
$0\le n<p$ and $u\in\Zp$,
\[
 \Gamma_p(1+n+pu)\equiv
 (-1)^{n+1}W_p^u n!\prod_{j=1}^n(1+pu/j)\pmod{p^3}.
\]
For integral $u\ge0$ separate the full blocks of $p$ factors.
Each contributes $W_p$ modulo $p^3$ since
$\sum_{1\le j<p}1/j^2\equiv0\bmod p$ by permutation and
$\sum_{1\le j<p}1/j\equiv0\bmod p^2$ by pairing $j,p-j$.
Wilson's theorem gives $W_p\in1+p\Zp$, so continuity extends
the evaluation to $\Zp$. We also have
$\Gamma_p(v)^2\Gamma_p(1-v)^2=1$ for $v\in\Zp$:
the squared product is unchanged by translation by one by the
defining recurrence, hence is constant by density and equals one
at zero. For $u=-a/q$, $n=n_a$, the argument is $1-\{ap/q\}$.
Multiplication by $p$ permutes $Q_q$ at split primes and maps
$Q_q$ onto $-Q_q$ at inert primes. Squaring the block evaluation
and using reflection proves the first formula.
\end{proof}

For $q=19$ define
\[
 R_{19}(p)=
 \left(\binom{n_8}{n_1}\binom{n_{10}}{n_4}
              \bigg/\binom{n_5}{n_2}\right)^2,\quad
 e_{a,b}=n_a-n_b-n_{a-b}\in\{0,1\},
\]
\[
 K_p=\frac{(1+n_3)^{e_{5,2}}}
 {(1+n_7)^{e_{8,1}}(1+n_6)^{e_{10,4}}}.
\]
For $r\in\{1,\ldots,18\}$ congruent to $p\bmod19$, define
$\kappa_r$ by replacing $1+n_a$ in $K_p$ with $1-\{ar/19\}$.
The carries depend only on $r$ and $K_p\equiv\kappa_r\bmod p$.
All the factors that occur with positive carry are units since
$n_{a-b}+1=n_a-n_b<p$. Put $s_a=1$ for $a=8,10,2,3$ and
$s_a=-1$ for $a=1,7,4,6,5$, with all others zero. Then
\begin{equation}\label{carry19}
 U_{19}(p)^{2\varepsilon}\equiv
 \frac{R_{19}(p)}{K_p^2}
 \prod_{a=1}^{10}\prod_{j=1}^{n_a}
       \left(1-\frac{pa}{19j}\right)^{2s_a}\pmod{p^3}.
\end{equation}
Indeed, removing the carries leaves
$R_{19}(p)/K_p^2=\prod_a(n_a!)^{2s_a}$.
Apply the preceding block evaluation with exponents $2s_a$.
The Wilson factors cancel since $\sum_a as_a=0$.
After reflection the gamma arguments have numerators given by
multiplying $-8,-10,-2,-3,1,7,4,6,5$ by $p$ modulo 19.
Before this multiplication these nine residues form $Q_{19}$.

In particular $R_{19}(p)\equiv\kappa_r^2 U_{19}(p)^{2\varepsilon}
\bmod p$. The two sets of carries give
\[
\begin{array}{c|rrrrrrrrr}
 r&1&4&5&6&7&9&11&16&17\\\hline
 \kappa_r&1&1/2&4/3&1/2&1&11/3&1&9/2&3/7\\[2pt]
 r&2&3&8&10&12&13&14&15&18\\\hline
 \kappa_r&19/7&19&266/9&19/6&19/22&19/4&19/11&19/9&19/14
\end{array}
\]
At a split prime Theorem~\ref{D} and the separate calculation
at $5$ give
\[
 V\equiv\frac{1183}{72}y^2
 \equiv-\frac{1183}{1368}x^2
 \equiv-\frac{1183}{1368\kappa_r^2}R_{19}(p)\pmod p .
\]
These are all nine residues of \cite[Conjecture 5.34(i)]{SA}.
At inert primes substitution into the printed table of
\cite[Conjecture 5.34(ii)]{SA} gives the coefficient
$19/(12\kappa_r^2)$ in every class. Thus its remaining assertion
is equivalent to the single equality
\begin{equation}\label{inerttarget}
 V\equiv\frac{19}{12U_{19}(p)^2}\pmod p .
\end{equation}
Equation~\eqref{carry19} proves the normalization in
\eqref{inerttarget}. The evaluation of $V$ at inert primes is a
separate requirement.

\begin{proposition}[An equivalent derivative test]\label{der19}
Let $p>3$ be inert in $\mathbb Q(\sqrt{-19})$. Put $z=-1/512$,
choose either root of $4t(1-t)=z$ in $\mathbb F_{p^2}$ and define
\[
 H(t)=\sum_{k=0}^{\lfloor p/6\rfloor}
     \frac{(1/6)_k(5/6)_k}{k!^2}t^k,\qquad
 P_p=\prod_{a\in Q_{19}}\lfloor ap/19\rfloor ! .
\]
Here $(x)_k=x(x+1)\cdots(x+k-1)$, with $(x)_0=1$.
Then $H(t)=0$, $H'(t)\ne0$ and \eqref{inerttarget} is equivalent to
\[
 6\psi z^2 P_p^2 H'(t)^2=-19\quad\text{in }\mathbb F_{p^2}.
\]
\end{proposition}
\begin{proof}
In characteristic zero the square of the full Gauss series at $t$
is the hypergeometric series with coefficients $a_k$ at $4t(1-t)$.
Indeed, setting $u=4t(1-t)$ in the Gauss equation
$t(1-t)y''+(1-2t)y'-cy=0$ gives
$\theta^2y=u(\theta y/2+cy/4)/(1-u)$.
Differentiating $y^2$ three times now yields the operator in
\eqref{rat}, and the constant coefficient is one. For $k<p$ the
first coefficient divisible by $p$ in each of the two hypergeometric
series occurs at $\lfloor p/6\rfloor+1$ by the factors $6j+1,6j+5$.
Comparing coefficients of $t$ through degree $p-1$ thus proves the
polynomial identity $F(4t(1-t))=H(t)^2$ in characteristic $p$,
because both degrees are at most $2\lfloor p/6\rfloor$.
The inert value of $S$ proved above gives $H(t)=0$.
The Gauss equation still holds after reduction since the first
omitted coefficient vanishes. A double zero away from $0,1$
would force a zero polynomial by the Taylor recurrence up to its
degree, contradicting $H(0)=1$.
Now $\theta=t(1-t)(1-2t)^{-1}d/dt$, whence
$K=0$, $T=2\psi(\theta H)^2$ modulo $p$.
By \eqref{vc} this gives $V=-\psi z^2 H'(t)^2/2$.
Proposition~\ref{gkprop} gives $U_{19}(p)^{-2}\equiv P_p^{-2}$
at inert primes. Substitution proves the equivalence for both roots.
\end{proof}

\subsection{Two de Rham lines of discriminant \texorpdfstring{$-19$}{-19}}\label{seccm19}
Throughout this subsection let $q=19$, $Q=Q_{19}$ and
$\tau=(1+i\sqrt q)/2$. We use the two curves over $\mathbb Q$
\[
 E\colon y^2=f_0(x)=x^3-152x+722,\qquad
 C\colon x^q+y^q=1 ,
\]
taking the smooth projective model in each case. Write $\eta=dx/y$
on $E$. Our intermediate goal is the following identity.
\begin{proposition}\label{fermat19}
For every inert prime $p>3$, put $h=(p-1)/2$ and
$B_0=[x^{p-2}]f_0(x)^h$. Then
\[
 B_0^2 P_p^2\equiv 38^2\pmod p .
\]
\end{proposition}

For $1\le a<q$ let $b,c$ be the least positive residues of $4a,5a$,
respectively. Write $a+b=c+q\delta_a$ and put
\[
 \lambda_a=\begin{cases}q&\delta_a=0,\\ c&\delta_a=1,\end{cases}
 \qquad \omega_a=\lambda_a x^{a-1} y^{b-q} dx .
\]
Indices on these differentials are read modulo $q$.
Let $\omega_+$ be the exterior product of the $\omega_a$ for $a\in Q$
in increasing order and use the negatives in the corresponding order
for $\omega_-$. Each product belongs to $\bigwedge^9 H^1_{\rm dR}(C)$.

We record the lattices and pairings. Over $\mathbb C$ let
$\alpha,\beta$ multiply $x,y$, respectively, by $\zeta=\exp(2\pi i/q)$.
The simultaneous character $(a,b)$ for their pullbacks has dimension
one in $H^1$. Indeed the monomial differentials for positive pairs
of sum less than $q$ give a basis of holomorphic differentials by
adjunction, and their conjugates supply the opposite characters.
For $\delta_a=0$ the form $\omega_a$ is holomorphic. Put
$r=q-a-b$. At infinity use $u=1/x$, $v=y/x$ and $v^q=u^q-1$.
Then
\[
 \omega_a=-q u^{r-1}v^{b-q}du,\qquad
 \omega_{-a}=-r u^{-r-1}v^{-b}du .
\]
Neither form has other poles, and both have residue zero. The residue
of a local primitive of $\omega_a$ times $\omega_{-a}$ is
$qv(0)^{-q}=-q$ at each of the $q$ points. Thus the cup product
is $\pm q^2$ with the algebraic trace convention. For $p>q$ both
classes are integral and primitive. Indeed the polar part at infinity
has an integral primitive, since $1\le r<q$. Subtraction of its
differential gives a regular local representative and the primitive
gives the transition function in the de Rham complex. The cup product
is a unit. This also identifies the integral generators of these
character lines after adjoining $\zeta$ over $\Zp$.

On $E$, the discriminant is $-64q^3$ and $j=-96^3=j(\tau)$
\cite[Table~5]{DGKY19}. Hence $E$ has complex multiplication by the
full ring of $\mathbb Q(\sqrt{-q})$. There is a rational de Rham
basis
\[
 \eta,\qquad \nu=(x+d)\eta,\qquad d\in\mathbb Q ,
\]
of opposite Hodge types after complex comparison. In fact, the
classes $\eta,x\eta$ have cup product $\pm4$ by the residue formula
at infinity, using $-x/y$ as parameter. Take an endomorphism
corresponding to $\sqrt{-q}$, defined over $\overline{\mathbb Q}$.
Its two eigenspaces are the holomorphic line and its complex conjugate.
The latter has a unique representative of the displayed form in
cohomology. An automorphism of $\overline{\mathbb Q}/\mathbb Q$
sends the endomorphism to itself or its negative, and fixes the
holomorphic line. It therefore preserves the other line as well,
proving rationality of $d$. At $p>q$ the endomorphism extends over
a valuation ring of good reduction, by the N\'eron mapping property.
The eigenvalues differ by a unit. The integral projector onto the
second line along $\eta$ sends $x\eta$ to $\nu$, so $d\in\Zp$.
Here $x\eta$ itself is integral by the polar primitive construction
at the double pole, and $\eta,x\eta$ are a basis by their unit pairing.

\begin{lemma}\label{tensor19}
There is a rational Betti Hodge morphism
\[
 T\colon H^1_B(E)\longrightarrow
             \big(\textstyle\bigwedge^9 H^1_B(C)\big)(4)
\]
whose tensor square has rational de Rham realization. Suppressing the
standard de Rham Tate bases, that square takes
$\eta^{\otimes2}$ to $u_0^2\omega_+^{\otimes2}$ and
$\nu^{\otimes2}$ to $v_0^2\omega_-^{\otimes2}$, where
$v_0^2/u_0^2=38^2$. At every $p>q$ the tensor square commutes with
crystalline Frobenius, including the Tate factor $p^{-8}$ in its target.
\end{lemma}
\begin{proof}
Let $\gamma$ be the cycle obtained by applying
$(1-\alpha_*)(1-\beta_*)$ to the real arc from $(0,1)$ to $(1,0)$
in the first quadrant. The endpoints are killed by the two factors.
On the Betti character line $(a,b)$ normalize a vector $e_a$ by
$e_a(\gamma)=(1-\zeta^a)(1-\zeta^b)$. This is possible because
integration gives the comparison
\[
 \omega_a\longmapsto
 \frac{\lambda_a}{q}\,\mathrm B(a/q,b/q)e_a
 =\frac{\Gamma(a/q)\Gamma(b/q)}{\Gamma(c/q)}e_a .
\]
Indeed the integral over the arc is the beta integral after
substitution of $x^q$ and the translates supply the two nonzero
factors. The normalization $\lambda_a$ cancels the shift in the
denominator when $\delta_a=1$. The operators on rational Betti
cohomology and the cycle are rational, so the $e_a$ have coefficients
in $\mathbb Q(\zeta)$ and the coefficient automorphism
$\zeta\mapsto\zeta^m$ sends $e_a$ to $e_{ma}$.

Write $e_\pm$ for their two exterior products in the chosen orders.
Multiplication by either $4$ or $5$ permutes each of $\pm Q$. Thus
\[
 \omega_\pm\longmapsto G_\pm e_\pm,\qquad
 G_\pm=\prod_{a\in\pm Q}\Gamma(a/q)
\]
with least positive representatives. Since $\sum_{a\in Q}a=4q$,
we have $\sum_{a\in Q}\delta_a=4$, giving types $(5,4)$ and $(4,5)$.
The subgroup $Q$ acts by even permutations on each ordered product
because it has odd order. Multiplication by $-1$ exchanges the
products without a sign in our ordering. Consequently $e_\pm$ are
defined over the quadratic subfield $\mathbb Q(\sqrt{-q})$ and
exchanged by its conjugation.

Choose an oriented period basis of $E$ in which $\eta$ corresponds
to $\Omega e$, $e=(1,\tau)$, and $\nu$ to $\Omega'\bar e$. Then
$T$ sending $e,\bar e$ to $e_+,e_-$ times the Betti Tate generator
is rational by the coefficient action just proved. Its Hodge type is
$(0,0)$ after twisting. The de Rham Tate generator for the twist
$(4)$ compares to $(2\pi i)^{-4}$ times the Betti generator.
It follows that $T$ in complex de Rham coordinates sends $\eta,\nu$
to $u_0\omega_+,v_0\omega_-$, where
\[
 u_0=\frac{(2\pi)^4\Omega}{G_+},\qquad
 v_0=\frac{(2\pi)^4\Omega'}{G_-}.
\]

Let $\eta_D$ denote Dedekind's eta function. The Chowla--Selberg
formula for discriminant $-19$ and the reflection formula give
\[
 G_+/G_-=2\pi q|\eta_D(\tau)|^4,\qquad
 G_+G_-=(2\pi)^9/\sqrt q .
\]
For the first equality use \cite[(22)]{CS19} with class number one
and two roots of unity. For the second, the product of
$2\sin(\pi a/q)$ over $Q$ is $\sqrt q$ since $-Q$ complements $Q$.
The period lattice for $dx/(2y)$ is generated by $\Omega/2$ and
$\Omega\tau/2$. The standard lattice invariants therefore give
\[
 -64q^3=(4\pi/\Omega)^{12}\eta_D(\tau)^{24},\qquad
 48\cdot152=(4\pi/\Omega)^4 E_4(\tau).
\]
Here $E_4$ has constant term one and $E_4(\tau)>0$ since
$E_4(\tau)$ is real and its cube is $j(\tau)\eta_D(\tau)^{24}>0$.
In particular $\Omega^2=\pm|\Omega|^2$, with
$|\Omega|=4\pi|\eta_D(\tau)|^2/(\sqrt2\,q^{1/4})$.
The determinant of the period matrix gives
$\Omega\Omega'(\bar\tau-\tau)=\pm4(2\pi i)$ by the cup product above.
Substitution yields
\[
 u_0^2=\pm 2/q,\qquad u_0v_0=\pm4,\qquad
 v_0^2/u_0^2=4q^2 .
\]
Thus all four matrix entries on the tensor basis, including the
two mixed products, are rational. No descent of the unsquared
map in de Rham coordinates is needed.

For clarity we give the comparison argument. Via the Jacobian of $C$,
polarizations, the alternating projector and the K\"unneth decomposition,
$T^{\otimes2}$ is a rational Hodge tensor on a product of abelian
varieties over $\mathbb Q$. More explicitly, writing $J(C)$ for the Jacobian and using $H^1(E)^\vee=H^1(E)(1)$, the tensor lies in a direct summand of $H^{20}(E^2\times J(C)^{18})(10)$. The two dual factors add two twists to the eight from the two exterior powers. By Deligne's theorem and the de Rham--Hodge
theorem of Blasius \cite{Bla19}, as stated in \cite[Theorem~2.11 and endnotes on pp.~65--66]{Del19},
its Betti-to-\'etale realization at $p$ is identified over
$B_{\rm dR}$ with its de Rham realization for any choice of compatible
embeddings. The latter tensor is defined over $\mathbb Q$ in the
rational models above. Its image with scalar $1$ is therefore fixed
by $G_{\mathbb Q_p}$. Equivariance of comparison and injectivity of
scalar extension imply that the \'etale tensor itself is fixed by
$G_{\mathbb Q_p}$. Both curves have good reduction for $p>q$.
Good reduction crystalline comparison, compatible with de Rham
comparison, now identifies the morphism obtained by applying
$D_{\rm cris}$ with this same de Rham matrix over $\mathbb Q_p$
\cite{Cris19}. In particular it commutes with a single Frobenius,
with the twist $(8)$ contributing $p^{-8}$. The argument works at
each such prime and uses no exceptional set from a density theorem.
\end{proof}
\subsection{Cartier calculation and the inert evaluation}
Let $\Phi$ denote crystalline Frobenius on the integral first
cohomology of either curve at $p>q$, identified with de Rham cohomology
of the smooth lift. It multiplies cup products by $p$. Modulo $p$
we use the adjunction
\begin{equation}\label{cart19}
 \langle\Phi w,\xi\rangle=\langle w,\mathcal C\xi\rangle
 \quad\text{over }\Fp ,
\end{equation}
where $\mathcal C$ is Cartier and $\xi$ is a differential as above
with the indicated polar parts removed locally by primitives. Indeed,
by crystalline reduction \cite{BO19}, modulo $p$ the map on the
de Rham complex is Frobenius pullback. It kills differentials and
sends a \v Cech transition function $g$ to $g^p$. One may use the cover by the complement of the poles and an affine neighbourhood of them, shrinking the latter so the chosen polar primitives introduce no further poles there. The cup pairing with
$\xi$ is thus computed by residues of $g^p\xi$. Subtracting an exact
local differential from $\xi$ does not change them because $d(g^p)=0$.
The identity
$\operatorname{res}(g^p\xi)=\operatorname{res}(g\mathcal C\xi)^p$
and the residue field trace give \eqref{cart19}. Here
$\mathcal C\xi$ is regular because Cartier kills the exact polar parts.

\begin{proof}[Proof of Proposition~\ref{fermat19}]
The only inert prime with $3<p<19$ is $13$, where $B_0=P_p=12$
modulo $13$. Assume $p>q$. Put $n_i=\lfloor pi/q\rfloor$,
$i'=pi-qn_i$ for $1\le i<q$. Frobenius sends the line of $\omega_a$
to the line of $\omega_{a'}$, by functoriality for $\alpha,\beta$
over the unramified extension containing $\zeta$ and semilinearity
there. The matrix coefficients in our forms lie in $\Zp$ since the
curves and forms themselves are defined over $\Zp$.

Suppose $\delta_a=0$. Then $n_c=n_a+n_b+\delta_{a'}$. The identity
\[
 \omega_{a'}=\lambda_{a'} x^{pa-qn_a-1}
   (y^{b-q})^p(1-x^q)^{p-1-n_b}\,dx
\]
gives
\[
 \mathcal C\omega_{a'}=D_a\omega_a,\qquad
 D_a=\frac{\lambda_{a'}}q(-1)^{n_a}\binom{p-1-n_b}{n_a}
     =\pm\frac{n_c!}{n_a!n_b!}\quad\text{in }\Fp .
\]
In fact only the term of index $n_a$ has exponent $-1$ modulo $p$.
If $\delta_{a'}=1$ the extra factor is
$c'/q\equiv-n_c\bmod p$. In particular $D_a\ne0$. By
\eqref{cart19} applied to $\omega_{-a},\omega_{a'}$, the coefficient
of $\Phi\omega_{-a}$ on $\omega_{-a'}$ is a unit congruent to
$\pm D_a$, because both pairings are $\pm q^2$. The cup multiplier
then gives the coefficient of $\Phi\omega_a$ on $\omega_{a'}$ as
$p$ times a unit congruent to $\pm D_a^{-1}$.

For $\delta_a=1$ apply the unit calculation to the holomorphic
index $-a$. Since $n_{q-i}=p-1-n_i$, Wilson's identity gives
$(p-1-n_i)!\equiv(-1)^{n_i+1}/n_i!\bmod p$. Thus in both cases
the uniform expression is
\[
 \Phi\omega_a=p^{1-\delta_a} L_a\omega_{a'},\qquad
 L_a\equiv\pm\frac{n_a!n_b!}{n_c!}\pmod p .
\]
The residues $a'$ for $a\in Q$ run through $-Q$ since $p$ is inert.
The two permutations $a\mapsto b,c$ of $Q$ and the five holomorphic
indices give
\[
 \Phi\omega_+=p^5 L\omega_-,\qquad
 L\in\Zp^\times,\qquad L^2\equiv P_p^2\pmod p .
\]
Likewise $\Phi\omega_-$ is a multiple of $\omega_+$.

Apply Lemma~\ref{tensor19} to $\eta^{\otimes2}$. The image of its
Frobenius under the tensor square is
$p^{-8}u_0^2p^{10}L^2\omega_-^{\otimes2}$. The two images of
$\eta,\nu$ under the complex map are independent, so comparison of
the tensor coordinates, also for $\nu^{\otimes2}$, gives
\[
 \Phi\eta=pU\nu,\qquad U^2=\frac{u_0^2}{v_0^2}L^2,\qquad
 \Phi\nu=-U^{-1}\eta .
\]
The last coefficient follows from the cup multiplier. In particular
$U$ is a unit. By \eqref{cart19}, pairing $\Phi\nu$ with $\eta$
and then with $\nu$ shows that $\mathcal C\eta=0$ and
$\mathcal C\nu=U^{-1}\eta$ modulo $p$. Directly,
$\mathcal C(x\eta)=B_0\eta$ since $1/y=f_0(x)^h/y^p$ and
$\deg(xf_0^h)<2p-1$. Thus $B_0\equiv U^{-1}\bmod p$, proving
the assertion after squaring.
\end{proof}

\begin{proposition}\label{eval19}
Equation~\eqref{inerttarget} holds at every inert prime $p>3$.
In particular all nine inert classes of \cite[Conjecture~5.34(ii)]{SA}
follow.
\end{proposition}
\begin{proof}
Use $z,t,H$ from Proposition~\ref{der19}, $s=1-2t$ and $h=(p-1)/2$.
Over $\Fp[t]$ set
\[
 f=X^3-X/48+s/864,\qquad
 A=[X^{p-1}]f^h,\qquad B=[X^{p-2}]f^h .
\]
We have $A=H(t)$. Indeed translation $X=x+1/12$ preserves the
coefficient of degree $p-1$ since $\deg f^h<2p-1$, and gives
$x^3+x^2/4-t/432$. Consequently
\[
 A=4^{-h}\sum_{0\le j\le h/3}
      \binom h{3j}\binom{3j}j(-64t/432)^j .
\]
Here $4^h=1$ and $h=-1/2$ in $\Fp$, giving the claimed coefficients
by the triplication and duplication products.

With $g=-2X^2-sX/6+1/36$, direct multiplication gives
\[
 -\tfrac12 t(1-t)\partial_t f
   =(X-s/12) f + f\partial_Xg-\tfrac12g\partial_X f .
\]
Multiply by $f^{h-1}$ and extract degree $p-1$. The last two terms
combine to $\partial_X(gf^h)$ after multiplication and contribute
zero. Thus $t(1-t)H'(t)=B-sH(t)/12$. At the chosen root $H(t)=0$,
so $zH'(t)=4B$.

Now $s^2=9\cdot114/32^2$. Choose $k$ in an algebraic closure with
$k^2=3/(256s)$. Then $k^4=1/(64\cdot114)$ and
$f(k^2x)=k^6 f_0(x)$. It follows that
\[
 B=k^{p+1}B_0,\qquad
 B^2=\leg{114}{p}\frac{B_0^2}{64\cdot114}
     =-\psi\frac{B_0^2}{64\cdot114}.
\]
The sign uses $114=(-6)(-19)$ and inertness. Proposition~\ref{fermat19}
now gives
\[
 6\psi z^2P_p^2H'(t)^2
   =-\frac{96\cdot38^2}{64\cdot114}=-19 ,
\]
which proves the result by Proposition~\ref{der19}.
\end{proof}

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code} and \path{Reproducibility/R4}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

All finite tables may be regenerated by rational arithmetic. Use Python 3.12 with assertions enabled. Run \path{check_cubic_pair.py} for the cubic pair and \path{check_sextic.py} for the four sextic rows. Each checks the admissible primes through 251, the latter testing 197 prime and base pairs. In both cases the sums are formed directly from factorials or binomial coefficients, independently of the recurrence. For the three other bases use \path{check_00907.py} with argument \texttt{211}. This wider test also checks sums outside the scope of this paper. Run \path{check_cm15.py} with SymPy to reproduce the exact modular equation and both derivative constants in \S\ref{cubic}. The script \path{sextic_cm84.py} reconstructs the four rational maps over exact quadratic fields, tests their degree and coprimality, verifies the polynomial identities and both constants, then checks the seven exceptional pairs by direct summation. It uses SymPy with optional acceleration by \texttt{python-flint}. The algebraic certificates and the explicitly tabulated exceptional cases enter the proofs. The other prime ranges are diagnostics.

The file \path{check_floor84.py}
checks all 18 carry constants, 272 split congruences modulo $p^3$
and both signs at $q=19$ for $3<p<500$, $p\ne19$.
A second check, \path{python inert19.py ./jets84}, verifies the
full output checksum and evaluates the reduced floor identities
at $2{,}561$ split and $2{,}569$ inert primes through $49{,}999$.
It uses direct summation at 5 and omits 19. The inert tests
are numerical diagnostics. Run \path{python check_cm19.py 49999} for an independent check at all $2{,}569$ inert primes in that range. This computes the cubic coefficient by a multinomial sum, verifies the factorial product in the Cartier calculation and evaluates the derivative identity by finite field arithmetic. It does not test the comparison theorem.

\paragraph{Independent finite check.}
The accompanying \href{https://github.com/sapinedamo/supercongruences-atlas/tree/main/tools/period_jets}{CUDA and Python programs} check the paired inert second moments, all four sextic linear weights at $20{,}513$ admissible pairs and the seven exceptional products separately.
Compile \path{jets84.cu} with NVCC and run
\path{python jets84.py --portable ./jets84} with assertions enabled.
The recorded run used an RTX 3050 Laptop GPU, with the PrimeLabCUDA
2.0.0 sieve checked by trial division. It covered the $5{,}131$
primes from 5 through $49{,}999$. Direct integer binomial sums
independently checked the output through 251. The common receipt
\path{jets84.json} records the ranges, counts and SHA-256 checksum.
These finite tests do not prove the comparison or any uniform claim.

\section*{Provenance}
OpenAI ChatGPT and Codex assisted in the algebra, computations, writing and checking. The computations are finite tests. Independent human review of this draft, in particular its modular and crystalline inputs, remains pending.

\end{document}